\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{stiffc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Decay of correlations in spin-glass strips with occasional stiff columns},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, Edwards-Anderson model, strips, decay of correlations, heavy-tailed disorder, Gaussian isoperimetry}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\cW}{\mathcal W}
\newcommand{\cJ}{\mathcal J}
\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Decay of correlations in spin-glass strips\\ with occasional stiff columns}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25549655}}
\begin{document}
\maketitle
\begin{abstract}
We study Ising spin glasses at a fixed positive temperature on strips with \(N\) columns of \(m\) sites. The couplings between columns are independent, sub-Gaussian and of mean zero. Whatever the couplings inside the columns are, correlations decay along the strip on a length of at most \(e^{Cm}\), by an elementary estimate. We show that the length is at most \(e^{o(m)}\) when the couplings inside each column are independent and identically distributed nonzero variables of any sign, multiplied by an independent random strength which is common to the column and unbounded. Their law does not change with \(m\). If the strength has a power-law tail, the independent factors are symmetric with a bounded density and the couplings between the columns are Gaussian, the length is at most a power of \(m\). For very heavy tails the replica overlap then tends to zero on \(m\times m\) squares at every positive temperature. The proof looks at rare columns in which nearly all bonds are strong. Such a column can take few shapes, which makes its interaction with a similar neighbour much weaker than in the worst case. A column in which all bonds are very strong acts as one spin, and Gaussian isoperimetry shows that its effective coupling to the next such column is at most one in modulus with probability at least of order \(m^{-1/2}\). For independent couplings with one fixed law the method gives nothing better than \(e^{Cm}\), and for Gaussian or \(\pm1\) couplings the absence of spin-glass order on squares at low temperature remains open.
\end{abstract}

\section{Introduction}

\subsection{Strips and spin-glass order}\label{sec:model}

In the Edwards--Anderson model \cite{EA} neighbouring Ising spins are coupled by independent random variables of either sign. In two dimensions the spins are believed to be disordered at every positive temperature \cite{BM,HM}, but at low temperature we know of no proof for the standard laws of the couplings, such as Gaussian or \(\pm1\); see \cite{Newman} for the question. We study a related question on strips. How far do correlations reach along a strip of width \(m\), and what changes if some columns of the strip have much stronger couplings than others?

\paragraph{The model.} A strip has columns \(x=1,\dots,N\), each with \(m\ge3\) sites \(y=1,\dots,m\). The sites of a column form a path or a cycle, with the same choice for all columns. The spins \(\sigma_{x,y}=\pm1\) have the Gibbs weight
\begin{equation}\label{eq:gibbs}
 \exp\Bigl(\beta\sum J_{x,y}\,\sigma_{x,y}\sigma_{x,y+1}+\beta\sum K_{x,y}\,\sigma_{x,y}\sigma_{x+1,y}\Bigr),\qquad 0<\beta<\infty .
\end{equation}
The first sum runs over the \emph{vertical} bonds, the \(m-1\) or \(m\) bonds inside each column, with \(\sigma_{x,m+1}=\sigma_{x,1}\) for cycles. The second runs over the \emph{horizontal} bonds between columns \(x\) and \(x+1\) with \(1\le x<N\). We write \(\ang{\cdot}\) for the Gibbs expectation at fixed couplings and \(\E\) for the average over the couplings. Throughout we assume the following.
\begin{itemize}
\item The horizontal couplings \(K_{x,y}\) are independent of each other and of the vertical ones, and sub-Gaussian with a fixed parameter \(A>0\), that is, \(\E e^{tK_{x,y}}\le e^{A^2t^2/2}\) for all real \(t\). In particular they have mean zero. Gaussian couplings of variance \(A^2\) and fair signs \(\pm A\) are examples.
\item The vectors \((J_{x,y})_y\), \(x=1,\dots,N\), are independent and identically distributed. Their law may depend on \(m\). Nothing is assumed about the signs or about independence inside a column unless we say so.
\end{itemize}

\paragraph{What the absence of order means here.} Let \(\sigma,\sigma'\) be two replicas, drawn independently from the Gibbs measure with the same couplings, and let \(R=(Nm)^{-1}\sum_a\sigma_a\sigma'_a\) be their overlap. Then
\begin{equation}\label{eq:overlap}
 \E\ang{R^2}=\frac1{(Nm)^2}\sum_{a,b}\E\ang{\sigma_a\sigma_b}^2 .
\end{equation}
We say that there is no spin-glass order along a sequence of strips if \(\E\ang{R^2}\to0\). For fixed \(m\) and \(N\to\infty\) this always holds, because a strip of fixed width is one-dimensional. The question is how long the strip has to be compared with its width. Suppose that
\begin{equation}\label{eq:length}
 \E|\ang{\sigma_a\sigma_b}|\le2e^{-n/\ell_m}\qquad\text{whenever the columns of \(a\) and \(b\) are at distance \(n\).}
\end{equation}
We then say that correlations decay on the length \(\ell_m\). All our theorems are upper bounds on such lengths. We have \(\ang{\sigma_a\sigma_b}^2\le|\ang{\sigma_a\sigma_b}|\), at most two columns are at a given distance from that of \(a\), and \(\sum_{n\ge0}e^{-n/\ell}\le1+\ell\). Summing \eqref{eq:overlap} over \(b\) for fixed \(a\) gives
\begin{equation}\label{eq:R}
 \E\ang{R^2}\le\frac{4(1+\ell_m)}{N},
\end{equation}
and there is no spin-glass order when \(N\to\infty\) and \(N/\ell_m\to\infty\). So the results below are statements about the length \(\ell_m\). They exclude order on squares, \(N=m\), only if \(\ell_m=o(m)\). They concern finite strips at positive temperature whose first and last columns are free. If the columns are cycles, a square is a cylinder of equal length and circumference. They say nothing about uniqueness of infinite-volume Gibbs states or about ground states.

For comparison we record what holds for every law of the vertical couplings.

\begin{proposition}\label{pr:base}
For all \(m\), all \(N\) and all sites \(a,b\) in columns at distance \(n\),
\[
 \E|\ang{\sigma_a\sigma_b}|\le\exp\bigl(-e^{-2\beta Am}\,n\bigr).
\]
\end{proposition}

The proof follows Lemma~\ref{le:reveal}. For Gaussian couplings it is the argument of \cite[Section~3]{PeiTilt}. It allows for all configurations of every column, and the exponential length reflects this. Columns with strong internal couplings do better.

\subsection{Results}\label{sec:results}

\paragraph{Stiff columns.} Let \(s>0\) and \(0\le\rho<1\). A vertical bond is \emph{strong} if \(|J_{x,y}|\ge s\). A column is \emph{\((s,\rho)\)-stiff} if at most \(\rho m\) of its vertical bonds are not strong. Let \(\pi_m(s,\rho)\) be the probability that a given column is \((s,\rho)\)-stiff. With \(H(\varepsilon)=-\varepsilon\log\varepsilon-(1-\varepsilon)\log(1-\varepsilon)\) put \(\varepsilon_s=(6A+1/\beta)/s\) and, if \(\varepsilon_s\le1\),
\begin{equation}\label{eq:omega}
 \omega(s,\rho)=2\beta A\sqrt{6\bigl(H(\varepsilon_s)+\rho\log2\bigr)} .
\end{equation}
At fixed \(\beta\) and \(A\), \(\omega(s,\rho)\to0\) as \(s\to\infty\) and \(\rho\to0\).

\Needspace{8\baselineskip}
\begin{theorem}\label{th:stiff}
Fix \(s\) and \(\rho\) with \(\varepsilon_s<1/2\). There are a sequence \(o(1)\) and a threshold for \(m\), which depend only on \(\beta,A,s,\rho\), such that for all \(m\) above the threshold, all \(N\) and all sites \(a,b\) in columns at distance \(n\),
\[
 \E|\ang{\sigma_a\sigma_b}|\le2e^{-\lambda_mn},\qquad \lambda_m=\tfrac1{64}\,\pi_m(s,\rho)^2\,e^{-(\omega(s,\rho)+o(1))m}.
\]
\end{theorem}

In particular neither the threshold nor the \(o(1)\) depends on the law of the vertical couplings.

\begin{corollary}[a fixed law]\label{co:fixed}
Let \(J_{x,y}=S_x\zeta_{x,y}\), where the \(\zeta_{x,y}\) are independent and identically distributed with \(\Prob(\zeta=0)=0\), and the strengths \(S_x\ge0\) are independent and identically distributed, independent of the \(\zeta_{x,y}\), and unbounded, that is, \(\Prob(S_x\ge t)>0\) for all \(t\). Then \eqref{eq:length} holds with some \(\ell_m=e^{o(m)}\) for all large \(m\), all \(N\) and all \(a,b\). There is no spin-glass order on strips with \(N/\ell_m\to\infty\).
\end{corollary}

The law of the vertical couplings in Corollary~\ref{co:fixed} is the same for all \(m\), and the signs of the \(\zeta_{x,y}\) are arbitrary. With \(S_x>0\) and with symmetric \(\zeta_{x,y}\) and \(K_{x,y}\) which have no atom at zero, the signs of all bonds are independent and fair, as in the Edwards--Anderson model. What distinguishes the two models is the factor \(S_x\), which makes the moduli inside a column dependent.

For independent vertical couplings the theorem gives a length below the exponential only if their size grows.

\begin{corollary}[strong independent couplings]\label{co:aniso}
Let all \(J_{x,y}\) be independent with the law of \(r\zeta\), where \(r>0\) and \(\Prob(\zeta=0)=0\). For fixed \(\beta\), \(A\) and a fixed law of \(\zeta\) there are \(r_0\) and numbers \(\delta(r)\to0\) as \(r\to\infty\) such that for \(r\ge r_0\) and \(m\ge m_0(r)\) the bound \eqref{eq:length} holds with \(\ell_m=e^{\delta(r)m}\). For every sequence \(r=r_m\to\infty\) it holds with some \(\ell_m=e^{o(m)}\).
\end{corollary}

\paragraph{Rigid columns.} A column is \emph{frustrated} if its sites form a cycle, all its vertical couplings are nonzero and the product of their signs is \(-1\). Put \(s_m=(6+1/\beta)m\). A column is \emph{rigid} if \(|J_{x,y}|\ge s_m\) for all its vertical bonds and it is not frustrated. Let \(p_m\) be the probability that a given column is rigid.

\Needspace{7\baselineskip}
\begin{theorem}\label{th:rigid}
Let the horizontal couplings be standard Gaussian. There are \(c=c(\beta)>0\) and \(m_0(\beta)\) such that for all \(m\ge m_0(\beta)\), all \(N\) and all sites \(a,b\) in columns at distance \(n\),
\[
 \E|\ang{\sigma_a\sigma_b}|\le2\exp\bigl(-c\,m^{-1/2}p_m\,n\bigr).
\]
\end{theorem}

\begin{corollary}[power-law strengths]\label{co:power}
Let the horizontal couplings be standard Gaussian and let \(J_{x,y}=S_x\zeta_{x,y}\) as in Corollary~\ref{co:fixed}, with \(\zeta\) symmetric. Suppose that \(\Prob(S_x\ge t)\ge c_1t^{-\alpha}\) for \(t\ge1\) and \(\Prob(|\zeta|\le t)\le c_2t\) for \(t>0\), with \(\alpha,c_1,c_2>0\). Then
\[
 \E|\ang{\sigma_a\sigma_b}|\le2\exp\bigl(-c\,m^{-2\alpha-1/2}\,n\bigr)\qquad(m\ge m_1),
\]
where \(c>0\) and \(m_1\) depend on \(\beta,\alpha,c_1,c_2\). If \(|\zeta|\ge1\) almost surely, the exponent \(-2\alpha-\frac12\) can be replaced by \(-\alpha-\frac12\).
\end{corollary}

\begin{corollary}[squares]\label{co:squares}
Let the horizontal couplings be standard Gaussian. If \(\sqrt m\,p_m\to\infty\), then \(\E\ang{R^2}\to0\) on \(m\times m\) squares as \(m\to\infty\). This applies at every \(0<\beta<\infty\) to the laws of Corollary~\ref{co:power} with \(\alpha<1/4\), and with \(\alpha<1/2\) if \(|\zeta|\ge1\).
\end{corollary}

As an example, let \(\zeta_{x,y}\) be standard Gaussian and let \(S_x^2\) have an inverse gamma law with shape \(\alpha/2\). Given the strengths, all couplings are independent Gaussians. Each vertical coupling has, up to scale, a Student law with \(\alpha\) degrees of freedom, and all signs are independent and fair. The length is then at most a power of \(m\) for every \(\alpha>0\), and there is no spin-glass order on squares if \(\alpha<1/4\). These last laws have very heavy tails, for which rigid columns occur in a square at distances much smaller than its side.

\paragraph{What stays open.} None of this settles the Edwards--Anderson model with independent couplings of one fixed law, for instance Gaussian or \(\pm1\), on squares at low temperature. There, for large \(m\), a column is stiff with probability at most \(e^{-cm}\) once \(s\) is large and \(\rho\) is small, and the lengths we get are again exponential in \(m\). Section~\ref{sec:open} says more about this.

\subsection{Related work}\label{sec:related}

\paragraph{Bounds from cuts.} Reversing all spins on one side of a cut is the basis of Lemma~\ref{le:reveal}. For neighbouring selected columns the lemma follows from an identity at fixed couplings in the proof of \cite[Corollary~2]{PeiTilt}. For disjoint cuts and independent Gaussian couplings that corollary gives a product bound on \(\E|\ang{\sigma_a\sigma_b}|\), and on strips a length exponential in the width, as in Proposition~\ref{pr:base}. For independent fair \(\pm1\) couplings, the mean absolute correlation of two spins at horizontal distance \(n\) tends to zero on strips of width \(m\le c\log n\) with \(c<1/4\), uniformly down to zero temperature \cite{PeiLog}.

A subexponential estimate of another kind is known for independent standard Gaussian couplings. At every fixed positive temperature the expected projective diameter \(D\) of the transfer matrix between concentric squares of sides \(L\) and \(3L\) is \(o(L)\) \cite[Theorem~1]{PeiUnif}, without a rate. For a block of a strip the couplings \eqref{eq:u} between its two end columns satisfy \(|u|\le D/4\), where \(D\) is the projective diameter of the block. If \(\E D=o(m)\) held for blocks whose length is of order \(m\), Lemma~\ref{le:reveal} and Jensen's inequality would give the length \(e^{o(m)}\) for these couplings as well. This step is not in \cite{PeiUnif}, and we have not carried it out. Corollary~\ref{co:fixed} holds for all sub-Gaussian horizontal couplings, for instance \(\pm A\), and Theorem~\ref{th:stiff} has an explicit rate. We are not aware of an earlier bound at low temperature which is polynomial in the width, for nonzero couplings whose signs vary independently from bond to bond.

\paragraph{Disorder shared by a column.} In the model of McCoy and Wu \cite{MW} and in its versions with couplings of either sign \cite{KB,SM} the couplings are constant along infinitely long columns, and exact methods apply. If the pairs of couplings belonging to the columns are independent, identically distributed and integrable, the coupling along the column has a symmetric law and the one between columns is almost surely nonzero, then the averaged squared correlations decay at every positive temperature, uniformly over the strips formed by finitely many columns \cite[Corollary~4]{PeiMW}. Here only the strength is shared by a column, the signs vary from bond to bond, and the model is not known to be solvable.

\paragraph{Absence of order in two dimensions.} Some two-dimensional laws with frustration are known to have no order at any positive temperature. Besides the layered model just mentioned, in the sense that averaged squared correlations decay, this includes diluted \(\pm1\) couplings slightly above the percolation threshold, where the Gibbs state is unique \cite{PeiDil}. For general two-dimensional spin systems with disorder, Dario, Harel and Peled \cite{DHP} bound the influence of boundary conditions on spatially averaged observables. Corollary~\ref{co:squares} gives a further class, for the overlap on finite squares.

\paragraph{Forced columns.} At zero temperature, columns whose configuration is forced up to a global sign reduce a strip of fixed width with atomless couplings to a chain of effective couplings \cite{PeiZero}. Theorem~\ref{th:rigid} uses this picture at positive temperature and controls the dependence on \(m\).

\subsection{How the proof works}\label{sec:idea}

Fix the spins of some selected columns up to one global sign per column. By spin-flip symmetry the signs then form an Ising chain without field, whose coupling between consecutive selected columns \(x_j<x_{j+1}\) is an explicit function \(u_j\) of the two revealed shapes and of the couplings between them. The correlation of two spins at the ends is at most the Gibbs average of \(\prod_j|\tanh u_j|\) (Lemma~\ref{le:reveal}). This holds for every choice of the columns, so we are free to select only convenient ones, depending on the couplings.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.72cm,y=0.42cm]
\foreach \x in {0,...,16}{\foreach \y in {0,...,5}{\draw[black!22,line width=0.4pt] (\x,\y)--(\x+1,\y);}}
\foreach \x in {1,2,4,5,6,8,9,10,11,13,14,16}{\draw[black!22,line width=0.4pt] (\x,0)--(\x,5);\foreach \y in {0,...,5}{\fill[black!38] (\x,\y) circle (1.1pt);}}
\foreach \x/\k in {3/1,7/2,12/3,15/4}{\draw[stiffc,line width=1.7pt] (\x,0)--(\x,5);\foreach \y in {0,...,5}{\fill[stiffc] (\x,\y) circle (1.9pt);}
\node[circle,draw=stiffc,fill=white,inner sep=1.4pt] (e\k) at (\x,-2.6) {\small\(\eta_{\k}\)};\draw[densely dotted,black!50] (\x,-0.35)--(e\k);}
\draw (e1)--node[above]{\small\(u_1\)}(e2);\draw (e2)--node[above]{\small\(u_2\)}(e3);\draw (e3)--node[above]{\small\(u_3\)}(e4);
\foreach \y in {0,...,5}{\fill[black!38] (0,\y) circle (1.1pt);\fill[black!38] (17,\y) circle (1.1pt);}
\draw[black!22,line width=0.4pt] (0,0)--(0,5) (17,0)--(17,5);
\fill (0,3) circle (2.2pt) node[left=2pt]{\small\(a\)};\fill (17,1) circle (2.2pt) node[right=2pt]{\small\(b\)};
\end{tikzpicture}
\caption{Selected columns (thick) and the chain of their signs. Given the shapes of the selected columns, the signs \(\eta_j\) form an Ising chain with couplings \(u_j\). If the selected columns are rigid, each has a single shape up to rare exceptions, and \(u_j\) is a function of the couplings alone.}
\label{fig:chain}
\end{figure}

For two neighbouring columns with shapes \(\varphi,\varphi'\) the coupling is \(u=\beta\sum_yK_{x,y}\varphi_y\varphi'_y\). At fixed shapes this is typically of order \(\sqrt m\), but the shapes depend on the \(K_{x,y}\), and a union bound over all pairs of shapes gives only \(|u|\le Cm\). If both columns are stiff, violating a strong bond is expensive, so with high conditional probability only few strong bonds are violated (Lemma~\ref{le:walls}). The number of relevant shapes is then \(e^{\epsilon m}\) with \(\epsilon\) small, and the union bound gives \(|u|\le\epsilon'm\) with \(\epsilon'\) small, outside an event of small probability for the horizontal couplings. Each stiff pair for which this holds reduces the correlation by a factor \(1-\frac12e^{-2\epsilon'm}\), which leads to Theorem~\ref{th:stiff}.

If the selected columns are rigid, each of them has one shape, up to an event of conditional probability \(e^{-m}\), provided that the horizontal couplings next to it are not exceptionally large. They need not be neighbours any more, since \(u_j\) is then a function of the couplings only (Figure~\ref{fig:chain}). As a function of the \(m\) Gaussian couplings next to column \(x_j\) it is odd and Lipschitz with constant \(\beta\sqrt m\), and the Gaussian isoperimetric inequality gives \(\Prob(|u_j|\le1)\ge c\,m^{-1/2}\) (Lemma~\ref{le:iso}). So on average one rigid column in about \(\sqrt m\) reduces the correlation by a constant factor. This is Theorem~\ref{th:rigid}.

Theorem~\ref{th:stiff}, and the bounds \eqref{eq:length} and \eqref{eq:R} with some \(\ell_m=e^{o(m)}\) in the setting of Corollary~\ref{co:fixed}, are also proved in Lean~4 \cite{PeiLean}; the other results of this paper are not formalized.

\section{Revealing selected columns}\label{sec:reveal}

Select columns \(x_1<\dots<x_M\), \(M\ge2\), such that \(a\) lies in a column \(\le x_1\) and \(b\) in a column \(\ge x_M\). For \(\varphi,\varphi'\in\{\pm1\}^m\) let \(Z_j(\varphi,\varphi')\) be the partition function of the part of the strip strictly between columns \(x_j\) and \(x_{j+1}\), including the horizontal bonds which touch these two columns, with the spins of columns \(x_j\) and \(x_{j+1}\) fixed to \(\varphi\) and \(\varphi'\). If \(x_{j+1}=x_j+1\), this is \(\exp(\beta\sum_yK_{x_j,y}\varphi_y\varphi'_y)\). A global spin flip gives \(Z_j(-\varphi,-\varphi')=Z_j(\varphi,\varphi')\). Put
\begin{equation}\label{eq:u}
 u_j(\varphi,\varphi')=\tfrac12\log\frac{Z_j(\varphi,\varphi')}{Z_j(\varphi,-\varphi')} .
\end{equation}
This function is odd in \(\varphi\) and odd in \(\varphi'\). For neighbouring columns \(u_j(\varphi,\varphi')=\beta\sum_yK_{x_j,y}\varphi_y\varphi'_y\).

\begin{lemma}\label{le:reveal}
For selected columns as above,
\(\displaystyle|\ang{\sigma_a\sigma_b}|\le\Bigl\langle\prod_{j<M}\bigl|\tanh u_j(\sigma_{x_j},\sigma_{x_{j+1}})\bigr|\Bigr\rangle\), where \(\sigma_x=(\sigma_{x,y})_y\).
\end{lemma}
\begin{proof}
The joint law of the selected columns has the weight
\[
 W_-(\varphi_1)\,\prod_{j\le M}w_j(\varphi_j)\,\prod_{j<M}Z_j(\varphi_j,\varphi_{j+1})\,W_+(\varphi_M),
\]
where \(w_j\) is the Boltzmann factor of the vertical bonds of column \(x_j\), and \(W_-\) and \(W_+\) are the partition functions of the parts to the left of \(x_1\) and to the right of \(x_M\), given the adjacent column. The functions \(w_j,W_-,W_+\) are even. Write \(\varphi_j=\eta_jt_j\) with \(\eta_j=\pm1\) and with the shape \(t_j\) equal to \(+1\) at its first site. By \eqref{eq:u},
\[
 Z_j(\eta_jt_j,\eta_{j+1}t_{j+1})=\bigl[Z_j(t_j,t_{j+1})Z_j(t_j,-t_{j+1})\bigr]^{1/2}\exp\bigl(u_j(t_j,t_{j+1})\,\eta_j\eta_{j+1}\bigr).
\]
So given the shapes, the signs form an Ising chain without field, and the conditional mean of \(\eta_1\eta_M\) is \(\prod_{j<M}\tanh u_j(t_j,t_{j+1})\).

Given all selected columns, \(\sigma_a\) and \(\sigma_b\) are independent. Their conditional means \(\mu_-(\varphi_1)\) and \(\mu_+(\varphi_M)\) are odd functions with values in \([-1,1]\). If \(a\) lies in column \(x_1\), then \(\mu_-(\varphi_1)\) is a coordinate of \(\varphi_1\), and similarly for \(b\). Hence the conditional mean of \(\sigma_a\sigma_b\) given the shapes is \(\mu_-(t_1)\mu_+(t_M)\prod_{j<M}\tanh u_j(t_j,t_{j+1})\). Take the modulus and average over the shapes. By oddness \(|\tanh u_j|\) does not depend on the signs.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:base}]
The case \(n=0\) is trivial. For \(n\ge1\) select all columns from that of \(a\) to that of \(b\), assuming without loss of generality that \(a\) is on the left. Let \(|K|_x=\sum_y|K_{x,y}|\). Then \(|u_j|\le\beta|K|_{x_j}\) for all shapes, and \(1-\tanh t\ge e^{-2t}\) for \(t\ge0\). Lemma~\ref{le:reveal} and independence give
\[
 \E|\ang{\sigma_a\sigma_b}|\le\prod_{j=1}^n\E\tanh(\beta|K|_{x_j})\le\prod_{j=1}^n\bigl(1-\E e^{-2\beta|K|_{x_j}}\bigr).
\]
A sub-Gaussian variable with parameter \(A\) has variance at most \(A^2\), so \(\E|K|_x\le Am\). By Jensen's inequality \(\E e^{-2\beta|K|_x}\ge e^{-2\beta Am}\).
\end{proof}

To use columns which behave well only with high probability, we need a version of Lemma~\ref{le:reveal} with exceptional sets.

\begin{lemma}\label{le:sets}
For each \(j\le M\) let \(\cW_j\subset\{\pm1\}^m\) be nonempty with \(\cW_j=-\cW_j\), and let \(q_j\) be such that the conditional probability of \(\sigma_{x_j}\notin\cW_j\), given the spins in all other columns, is at most \(q_j\) whatever these spins are. For \(j<M\) let
\[
 \theta_j=\min\bigl\{1-|\tanh u_j(\varphi,\varphi')|:\varphi\in\cW_j,\ \varphi'\in\cW_{j+1}\bigr\}.
\]
If \(\cJ\subset\{1,\dots,M-1\}\) contains no two consecutive integers, then
\[
 |\ang{\sigma_a\sigma_b}|\le\prod_{j\in\cJ}\bigl(1-(1-q_j-q_{j+1})^+\,\theta_j\bigr).
\]
\end{lemma}
\begin{proof}
In Lemma~\ref{le:reveal} bound the factors with \(j\notin\cJ\) by one. For \(j\in\cJ\) the factor is at most \(1-\theta_j\1_{E_j}\), where \(E_j\) is the event that \(\sigma_{x_j}\in\cW_j\) and \(\sigma_{x_{j+1}}\in\cW_{j+1}\). The pairs \(\{x_j,x_{j+1}\}\) with \(j\in\cJ\) are disjoint. Take one \(j\in\cJ\) and condition on all spins outside columns \(x_j\) and \(x_{j+1}\). The bounds \(1-\theta_i\1_{E_i}\) for the other \(i\in\cJ\) are then fixed, and \(E_j\) fails with conditional probability at most \(q_j+q_{j+1}\). So the conditional mean of \(1-\theta_j\1_{E_j}\) is at most \(1-(1-q_j-q_{j+1})^+\theta_j\). Remove the factors in this way one after the other.
\end{proof}

\section{Stiff columns have few violated bonds}\label{sec:walls}

A configuration of column \(x\) \emph{violates} a vertical bond if \(J_{x,y}\sigma_{x,y}\sigma_{x,y+1}<0\). As before \(|K|_x=\sum_y|K_{x,y}|\) for \(1\le x<N\), and we put \(|K|_0=|K|_N=0\).

\begin{lemma}\label{le:walls}
Let \(k\ge0\) be an integer, and let \(\cW^k\) be the set of configurations of column \(x\) which violate at most \(k\) strong bonds. Given any values of the spins outside column \(x\), the conditional probability of \(\sigma_x\notin\cW^k\) is at most
\[
 2^m\exp\bigl(-2\beta sk'+2\beta(|K|_{x-1}+|K|_x)\bigr),
\]
with \(k'=k\) in general, and with \(k'=k+1\) if the column is not frustrated.
\end{lemma}
\begin{proof}
Given the other spins, \(\sigma_x\) has the weight \(\exp(\beta\sum_yJ_{x,y}\sigma_{x,y}\sigma_{x,y+1}+\sum_yf_y\sigma_{x,y})\) with \(\sum_y|f_y|\le\beta(|K|_{x-1}+|K|_x)\). Let \(V(\sigma_x)=2\sum|J_{x,y}|\) with the sum over the violated bonds, and let \(\tau\) minimize \(V\). Up to a constant the vertical part of the weight is \(e^{-\beta V}\). Comparing with the weight of \(\tau\), a single configuration \(\sigma_x\) has conditional probability at most
\[
 \exp\Bigl(-\beta\bigl(V(\sigma_x)-V(\tau)\bigr)+2\sum_y|f_y|\Bigr).
\]
Suppose that \(\sigma_x\) violates \(\nu\ge k+1\) strong bonds. If the column is not frustrated, then \(V(\tau)=0\) and \(V(\sigma_x)\ge2s\nu\ge2s(k+1)\). In a frustrated column every configuration violates at least one bond, and \(V(\tau)=2\min_y|J_{x,y}|\). One of the \(\nu\) violated strong bonds pays for \(V(\tau)\), so \(V(\sigma_x)-V(\tau)\ge2s(\nu-1)\ge2sk\). There are at most \(2^m\) configurations.
\end{proof}

If the column is \((s,\rho)\)-stiff and \(k\le m/2\), then
\begin{equation}\label{eq:count}
 |\cW^k|\le2\cdot2^{\rho m}\,e^{mH(k/m)} .
\end{equation}
Indeed \(\sigma_x\) is determined by its value at the first site, by the set of strong bonds it violates, and by the products \(\sigma_{x,y}\sigma_{x,y+1}\) on the at most \(\rho m\) bonds which are not strong. For the set of violated strong bonds there are at most \(\sum_{i\le k}\binom mi\le e^{mH(k/m)}\) choices.

For the horizontal couplings, \(\E e^{tK}\le e^{A^2t^2/2}\) at \(t=\pm1/A\) gives \(\E e^{|K|/A}\le2e^{1/2}\), so
\begin{equation}\label{eq:Ksum}
 \Prob\bigl(|K|_x>3Am\bigr)\le(2e^{1/2})^me^{-3m}\le e^{-m}.
\end{equation}
If \(|K|_{x-1}\) and \(|K|_x\) are at most \(3Am\) and \(sk'\ge(6A+1/\beta)m\), Lemma~\ref{le:walls} gives, whatever the spins in the other columns are,
\begin{equation}\label{eq:walls}
 \Prob\bigl(\sigma_x\notin\cW^k\mid\text{other columns}\bigr)\le2^me^{-12\beta Am-2m+12\beta Am}\le e^{-m}.
\end{equation}
Here and in \eqref{eq:rigid} the probability is that of the Gibbs measure at fixed couplings.

\section{Proof of Theorem~\ref{th:stiff}}\label{sec:stiff}

Let \(k=\lceil\varepsilon_sm\rceil\). Then \(sk\ge(6A+1/\beta)m\), and \eqref{eq:walls} holds with \(k'=k\). For large \(m\) we have \(k\le m/2\). Put
\[
 h_m=H(k/m)+\rho\log2+m^{-1/2},\qquad v_m=\beta Am\sqrt{6h_m} .
\]
As \(m\to\infty\), \(2v_m=(\omega(s,\rho)+o(1))m\), with an \(o(1)\) which depends only on \(\beta,A,s,\rho\).

\paragraph{Good pairs.} Consider two neighbouring columns \(x,x+1\) which are both \((s,\rho)\)-stiff, and fix all vertical couplings. The sets \(\cW^k(x)\) and \(\cW^k(x+1)\) of Lemma~\ref{le:walls} depend on the vertical couplings only. For fixed \(\varphi\in\cW^k(x)\) and \(\varphi'\in\cW^k(x+1)\), \(u(\varphi,\varphi')=\beta\sum_yK_{x,y}\varphi_y\varphi'_y\) is a sum of \(m\) independent terms, and \(\Prob(|u(\varphi,\varphi')|>v)\le2\exp(-v^2/(2\beta^2A^2m))\). Since \(v_m^2/(2\beta^2A^2m)=3h_mm\), a union bound with \eqref{eq:count} gives
\begin{equation}\label{eq:union}
 \Prob\Bigl(\max_{\varphi\in\cW^k(x),\,\varphi'\in\cW^k(x+1)}|u(\varphi,\varphi')|>v_m\Bigr)\le8\cdot4^{\rho m}e^{2mH(k/m)}e^{-3h_mm}\le8e^{-\sqrt m}.
\end{equation}
Call the pair \((x,x+1)\) \emph{good} if both columns are \((s,\rho)\)-stiff, if \(|K|_{x-1},|K|_x,|K|_{x+1}\le3Am\), and if \(|u(\varphi,\varphi')|\le v_m\) for all \(\varphi\in\cW^k(x)\) and \(\varphi'\in\cW^k(x+1)\). The vertical and horizontal couplings are independent, so by \eqref{eq:Ksum} and \eqref{eq:union} a pair is good with probability at least \(\pi_m(s,\rho)^2(1-3e^{-m}-8e^{-\sqrt m})\ge\frac12\pi_m(s,\rho)^2\) for large \(m\).

\paragraph{Decay.} Let \(a\) and \(b\) lie in columns \(x_a<x_b=x_a+n\). Consider the pairs \((x_a+4i+1,x_a+4i+2)\) with \(i\ge0\) and \(4i+2\le n\). There are at least \(n/4-1\) of them. The events that they are good involve different columns and different horizontal bonds, so they are independent. Select the columns of the good pairs. If there is at least one good pair, apply Lemma~\ref{le:sets} with \(\cJ\) the set of \(j\) for which \((x_j,x_{j+1})\) is a good pair, \(\cW_j=\cW^k(x_j)\) and \(q_j=e^{-m}\), see \eqref{eq:walls}. For these \(j\),
\[
 1-|\tanh u_j|\ge e^{-2|u_j|}\ge e^{-2v_m}
\]
on \(\cW_j\times\cW_{j+1}\). So each good pair contributes a factor at most \(1-(1-2e^{-m})e^{-2v_m}\le1-\frac12e^{-2v_m}\). Without a good pair we use the bound \(|\ang{\sigma_a\sigma_b}|\le1\). Taking expectations,
\[
 \E|\ang{\sigma_a\sigma_b}|\le\bigl(1-\tfrac14\pi_m(s,\rho)^2e^{-2v_m}\bigr)^{n/4-1}\le\tfrac43\exp\bigl(-\tfrac1{16}\pi_m(s,\rho)^2e^{-2v_m}n\bigr).
\]
This is stronger than the claim. For \(n=0\) the claim is trivial. \qed

\begin{proof}[Proof of Corollary~\ref{co:fixed}]
Let \(0<\rho<1\), and let \(s\) be so large that \(\varepsilon_s<1/2\). Choose \(z>0\) with \(\Prob(|\zeta|<z)<\rho/2\). If \(S_x\ge s/z\), a bond which is not strong has \(|\zeta_{x,y}|<z\), and by the law of large numbers at most \(\rho m\) bonds of the column have this property, with probability tending to one. So \(\liminf_m\pi_m(s,\rho)\ge\Prob(S_x\ge s/z)>0\), and Theorem~\ref{th:stiff} gives \(\limsup_mm^{-1}\log(1/\lambda_m)\le\omega(s,\rho)\).

Since \(\omega(s,\rho)\to0\) as \(s\to\infty\) and \(\rho\to0\), for every integer \(i\ge1\) there is \(m_i\) such that \eqref{eq:length} holds with \(\ell_m=e^{m/i}\) for all \(m\ge m_i\). Take \(m_i\) strictly increasing in \(i\) and put \(\ell_m=e^{m/i}\) for \(m_i\le m<m_{i+1}\). Then \(\ell_m=e^{o(m)}\). The last statement follows from \eqref{eq:R}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:aniso}]
Let \(0<\rho<1\) and \(\varepsilon_s<1/2\). Since \(\Prob(\zeta=0)=0\), we have \(\Prob(|r\zeta|<s)<\rho/2\) for large \(r\), and then \(\pi_m(s,\rho)\to1\) as \(m\to\infty\). By Theorem~\ref{th:stiff} the bound \eqref{eq:length} holds with \(\ell_m=e^{2\omega(s,\rho)m}\) for large \(m\), and as \(r\to\infty\) we may let \(s\to\infty\) and \(\rho\to0\). If \(r=r_m\to\infty\), then \(\pi_m(s,\rho)\to1\) for all fixed \(s\) and \(\rho>0\). The threshold and the \(o(1)\) in Theorem~\ref{th:stiff} do not depend on \(r\), so the choice of \(\ell_m\) in the previous proof applies.
\end{proof}

\section{Proof of Theorem~\ref{th:rigid}}\label{sec:rigid}

Now \(A=1\). Columns are rigid independently of each other, with probability \(p_m\) each. A rigid column has exactly two configurations \(\pm\tau_x\) which violate no bond. Use Lemma~\ref{le:walls} with \(s=s_m\), \(k=0\) and \(k'=1\), so that \(\cW^0=\{\pm\tau_x\}\). If \(|K|_{x-1},|K|_x\le3m\), then \eqref{eq:walls} reads
\begin{equation}\label{eq:rigid}
 \Prob\bigl(\sigma_x\ne\pm\tau_x\mid\text{other columns}\bigr)\le e^{-m}.
\end{equation}
Fix all vertical couplings. Let \(x_1<\dots<x_M\) be the rigid columns strictly between the columns of \(a\) and \(b\), and for \(j<M\) put \(u_j=u_j(\tau_{x_j},\tau_{x_{j+1}})\). This is a function of the couplings only.

\begin{lemma}\label{le:iso}
Conditionally on all couplings other than \(g=(K_{x_j,y})_y\),
\[
 \Prob(|u_j|\le1)\ge\tfrac23\min\Bigl(1,\frac1{\beta\sqrt m}\Bigr).
\]
\end{lemma}
\begin{proof}
As a function of \(g\in\R^m\), \(u_j\) is odd, since changing the sign of \(g\) has the same effect as changing the sign of the spins in column \(x_j\). Differentiating the two logarithms in \eqref{eq:u},
\[
 \frac{\partial u_j}{\partial g_y}=\frac\beta2\,\tau_{x_j,y}\bigl(\ang{\sigma_{x_j+1,y}}'-\ang{\sigma_{x_j+1,y}}''\bigr),
\]
with the means in the two systems whose partition functions are \(Z_j(\tau_{x_j},\tau_{x_{j+1}})\) and \(Z_j(\tau_{x_j},-\tau_{x_{j+1}})\). If \(x_{j+1}=x_j+1\), the spins \(\sigma_{x_j+1,y}\) are fixed to \(\pm\tau_{x_{j+1},y}\). So \(|\partial u_j/\partial g_y|\le\beta\), and \(u_j\) is Lipschitz with constant \(\Lambda=\beta\sqrt m\).

Since \(g\) has a symmetric law and \(u_j\) is odd, \(\Prob(u_j\le0)\ge\frac12\). The \(1/\Lambda\)-neighbourhood of \(\{u_j\le0\}\) is contained in \(\{u_j\le1\}\). By the Gaussian isoperimetric inequality \cite{Borell,ST}, \(\Prob(u_j\le1)\ge\Phi(1/\Lambda)\), where \(\Phi\) is the standard normal distribution function. Since \(\Prob(u_j<-1)=\Prob(u_j>1)\),
\[
 \Prob(|u_j|\le1)=2\Prob(u_j\le1)-1\ge2\Phi(1/\Lambda)-1 .
\]
The function \(\Phi\) is concave on \([0,\infty)\), so \(2\Phi(t)-1\ge(2\Phi(1)-1)\min(t,1)\) there, and \(2\Phi(1)-1>2/3\).
\end{proof}

Let \(\cJ=\{j<M:j\equiv1\bmod3\}\). For \(j\in\cJ\) let \(F_j\) be the event that \(|u_j|\le1\) and that \(|K|_x\le3m\) for \(x=x_j-1,\,x_j,\,x_{j+1}-1,\,x_{j+1}\). By Lemma~\ref{le:iso} and \eqref{eq:Ksum},
\[
 \Prob(F_j)\ge\tfrac23\min\Bigl(1,\frac1{\beta\sqrt m}\Bigr)-4e^{-m}\ge c_\beta m^{-1/2}\qquad(m\ge m_0(\beta))
\]
for some \(c_\beta\in(0,1]\). The event \(F_j\) depends only on the horizontal bonds between columns \(x_j-1\) and \(x_{j+1}+1\). For different \(j\in\cJ\) these sets of bonds are disjoint, because \(x_{j+1}<x_{j+2}<x_{j+3}\). So the \(F_j\), \(j\in\cJ\), are independent given the vertical couplings.

Apply Lemma~\ref{le:sets} with \(\cW_j=\{\pm\tau_{x_j}\}\), using only those \(j\in\cJ\) for which \(F_j\) occurs. For them \(q_j=q_{j+1}=e^{-m}\) by \eqref{eq:rigid}. For the other selected columns take \(q_j=1\); they do not enter the bound. Moreover \(\theta_j=1-\tanh|u_j|\ge1-\tanh1>\frac15\) for the \(j\) used, so the factor is at most \(1-(1-2e^{-m})/5\le\frac9{10}\). With \(\kappa=c_\beta m^{-1/2}/10\le1\), and since \(|\cJ|\ge(M-1)/3\),
\begin{equation}\label{eq:condvert}
 \E\bigl[|\ang{\sigma_a\sigma_b}|\bigm|\text{vertical couplings}\bigr]\le(1-\kappa)^{|\cJ|}\le e^{-\kappa(M-1)/3}.
\end{equation}
For \(M\le1\) the right side is at least one, and the bound is trivial.

Let \(n\ge1\). The number \(M\) of rigid columns is binomial with \(n-1\) trials and success probability \(p_m\). Since \(1-e^{-t}\ge3t/4\) for \(0\le t\le1/3\),
\[
 \E e^{-\kappa M/3}=\bigl(1-p_m(1-e^{-\kappa/3})\bigr)^{n-1}\le e^{-p_m\kappa(n-1)/4}.
\]
Hence \(\E|\ang{\sigma_a\sigma_b}|\le e^{\kappa/3+p_m\kappa/4}e^{-p_m\kappa n/4}\le2e^{-p_m\kappa n/4}\), which is the claim with \(c=c_\beta/40\). For \(n=0\) the claim is trivial. \qed

\begin{proof}[Proof of Corollary~\ref{co:power}]
Put \(c_3=1/(4c_2)\). Then \(\Prob(\min_y|\zeta_{x,y}|\le c_3/m)\le1/4\). The signs of the \(\zeta_{x,y}\) are independent and fair, and independent of the moduli, so the column is not frustrated with probability \(\frac12\) for a cycle and \(1\) for a path. Therefore, for large \(m\),
\[
 p_m\ge\tfrac38\,\Prob\bigl(S_x\ge s_mm/c_3\bigr)\ge c\,m^{-2\alpha}.
\]
If \(|\zeta|\ge1\), then \(p_m\ge\frac12\Prob(S_x\ge s_m)\ge c\,m^{-\alpha}\). Insert this in Theorem~\ref{th:rigid}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:squares}]
By Theorem~\ref{th:rigid}, \eqref{eq:length} holds with \(\ell_m=\sqrt m/(c\,p_m)=m/(c\sqrt m\,p_m)=o(m)\), and \eqref{eq:R} with \(N=m\) gives the first claim. In the setting of Corollary~\ref{co:power}, \(\sqrt m\,p_m\) is at least of order \(m^{1/2-2\alpha}\), or \(m^{1/2-\alpha}\) if \(|\zeta|\ge1\).
\end{proof}

\section{Limits of the method and open questions}\label{sec:open}

\paragraph{Independent couplings with a fixed law.} For independent vertical couplings with a fixed law Theorem~\ref{th:stiff} improves at most the constant in the exponential length. To make \(\omega(s,\rho)\) small one needs \(s\) large and \(\rho\) small. For \(\rho<\Prob(|J_{x,y}|<s)\) and large \(m\) a column is \((s,\rho)\)-stiff with probability at most \(e^{-cm}\), where \(c>0\) depends on \(s\), \(\rho\) and the law, so \(\lambda_m\) is exponentially small. For moderate \(s\) the factor \(e^{-\omega(s,\rho)m}\) is itself exponentially small. For \(\pm1\) couplings there are no strong bonds at all once \(s>1\). Theorem~\ref{th:rigid} gives less, since \(p_m\le\Prob(|J_{x,y}|\ge s_m)^{m-1}\) decays faster than any exponential. The present results do not answer the following questions, for independent Gaussian or \(\pm1\) couplings at a fixed low temperature.
\begin{enumerate}
\item[(i)] Does \eqref{eq:length} hold with \(\ell_m=e^{o(m)}\)?
\item[(ii)] Does it hold with \(\ell_m\) at most a power of \(m\)?
\item[(iii)] Does \(\E\ang{R^2}\to0\) on \(m\times m\) squares?
\end{enumerate}
For Gaussian couplings the estimate of \cite{PeiUnif} discussed in Section~\ref{sec:related} suggests a positive answer to (i). Since the two-dimensional model is believed to be disordered at every positive temperature, the true length should even stay bounded as \(m\to\infty\).

\paragraph{The factor \(m^{-1/2}\).} Let the horizontal couplings be standard Gaussian and let all columns be ferromagnetic, with internal couplings that tend to infinity at fixed \(m\) and \(N\). In the limit each column is a single spin, the interaction of neighbours is \(\beta\sqrt m\,g\) with a standard Gaussian \(g\), and
\begin{equation}\label{eq:sharp}
 \E\ang{\sigma_a\sigma_b}^2=\bigl(1-\E\operatorname{sech}^2(\beta\sqrt m\,g)\bigr)^n\ge\Bigl(1-\frac1{\beta\sqrt m}\Bigr)^n\qquad(\beta\sqrt m\ge1),
\end{equation}
because \(\E\operatorname{sech}^2(\Lambda g)\le(2\pi)^{-1/2}\int\operatorname{sech}^2(\Lambda t)\,dt=2/(\sqrt{2\pi}\,\Lambda)\). Here \(p_m=1\) once the internal couplings are at least \(s_m\), and Theorem~\ref{th:rigid} gives a length of order \(\sqrt m\). By \eqref{eq:sharp} no bound \eqref{eq:length} which is uniform over these column laws holds with \(\ell_m<\beta\sqrt m-1\). So the factor \(m^{-1/2}\) cannot be improved in general.

\paragraph{Other layers.} Apart from the bounded number of bonds per site, the proofs use that the best configuration of a column violates at most one bond and, for Theorem~\ref{th:rigid}, that a rigid column has a single shape up to a global sign. Planarity is not used. We expect the bounds on the length to carry over when columns are replaced by layers with \(m\) sites on a connected graph of bounded degree with unfrustrated internal couplings, for instance ferromagnetic layers of a three-dimensional slab. We have not written this out. The consequence for order depends on the dimension. On an \(m\times m\) square \(\sqrt m\) is much smaller than the side. For layers of \(m=L\times L\) sites it equals \(L\). If the internal couplings of ferromagnetic layers are sent to infinity first, at fixed \(L\), the computation in \eqref{eq:sharp}, which does not depend on the shape of the layers, shows that the limit of \(\E\ang{R^2}\) on \(L\times L\times L\) cubes is at least \((1-1/(\beta L))^{L}\) for \(\beta L\ge1\). This tends to \(e^{-1/\beta}>0\) as \(L\to\infty\).

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of the lemmas on small strips, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}